\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\newcommand\C{\mathbb C}
\newcommand\R{\mathbb R}
\newcommand\Z{\mathbb Z}

\DeclareMathOperator{\diag}{diag}

\theoremstyle{definition}

\allowdisplaybreaks

\usepackage{mathtools,microtype}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zd}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\title[Multidimensional super-resolution by joint Fourier shifts]{Deterministic multidimensional super-resolution by joint Fourier shifts with sharp error exponents}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Deterministic multidimensional super-resolution by joint Fourier shifts with sharp error exponents},pdfkeywords={multidimensional super-resolution, Prony method, matrix pencil, ESPRIT, joint eigenvalues, clustered Fourier matrices, minimax stability}}
\begin{document}
\begin{abstract}
We recover paired multidimensional frequencies from noisy rectangular Fourier samples by compressing a family of shifted Hankel matrices once. In Rayleigh units the matching error is bounded by the mean absolute sample error divided by the smallest amplitude and by the squared least singular value of a normalized half-array, up to constants depending only on dimension and sparsity. Successive products of observed eigenvalue gaps select a deterministic pencil using only dyadic shifts. Two-sided eigenvector quotients achieve the bound without coordinate separation or a dynamic range penalty. We also give a randomized algorithm and a stability certificate based on one fit. We prove matching minimax exponents on classes indexed by polynomial interpolation degree. In particular an affinely independent collapsing simplex has inverse-square amplification regardless of its cardinality, whereas a line of the same separation can have exponent twice the cardinality minus two.
\end{abstract}
\maketitle
\section{Paired recovery on a rectangular array}
Let $s\ge2$, $x_j\in(\R/\Z)^d$ distinct, $a=\min_j|a_j|>0$, and
\[
 y_n=\sum_{j=1}^s a_j e^{2\pi i n\cdot x_j}+\eta_n,\qquad
 0\le n_l<3L_l,\quad L_l\ge s .
\]
Use the distance $D(x,y)=\min(1,\max_l L_l\|x_l-y_l\|_{\R/\Z})$ and let $\delta$ be the minimum pair distance. For lists use bottleneck matching distance $d_B$ in $D$. Put $I=\prod_l\{0,\dots,L_l-1\}$, $M=|I|$, and
\[
 V_{pj}=M^{-1/2} e^{2\pi i p\cdot x_j},\quad p\in I,\qquad
 \gamma=\sigma_{\min}(V),\qquad
 \eps=\frac{\sum_n|\eta_n|}{3^d M}.
\]
The matrix has full rank by multiplying $s-1$ linear coordinate factors separating one point from the others. Constants below depend only on $s,d$.
\begin{thm}[Joint shift recovery]\label{th:joint}
If $\eps\le c a\gamma^2\delta$, the procedure below gives an unordered $s$-tuple $\widehat X$ satisfying
\[
                         d_B(\widehat X,X)\le C\eps/(a\gamma^2)
\]
with probability at least $1-\beta$ for any $0<\beta<1/2$. The noise is arbitrary and fixed before the randomization. The procedure uses one singular value decomposition, $O(\log(1/\beta))$ eigendecompositions of size $s$, and polynomial additional arithmetic on the array. It needs neither $a,\gamma,\delta$ nor an error estimate. The statement holds also with normalized $\ell_p$ error for any $1\le p\le\infty$.
\end{thm}
Theorem~\ref{th:dyadic} gives a deterministic version with only logarithmically many shifts per coordinate. Corollary~\ref{cor:fit} turns it into an a posteriori guarantee. The output keeps coordinates paired even when two projections coincide. The proof uses two inverses of the sampling matrix to transform all perturbations to one common diagonal coordinate system. Pairing there costs no further inverse singular value.

Kunis et al.~\cite[Theorem 3.1]{K} identify multivariate exponential parameters by the zero set of a moment kernel. Ehler, Kunis, Peter and Richter \cite[Theorem 2.1 and Section 2.2]{EK} recover coordinates by simultaneous diagonalization and random mixing under a separation condition. He, Kressner and Plestenjak \cite[Theorems 4.2 and 4.5]{HKP} analyze random linear combinations and two-sided Rayleigh quotients for joint eigenvalues. Our use of this principle couples long shifts to a nonasymptotic perturbation estimate uniform over the array dimensions. Liu and Zhang \cite{LZ} treat multidimensional resolution limits. In one dimension Fannjiang and Li \cite[Theorems 6.5 and 6.9]{FL} give optimal ESPRIT rates on separated clumps with $2m+1$ samples and $m\ge6s$. Batenkov, Goldman and Yomdin \cite[Theorem 2.10]{BGY} give the near-collision minimax benchmark. We address a different geometric issue: the same number of nearby points can yield different optimal exponents depending on their affine and polynomial relations. Recovery of a continuous sum with erasures \cite{ER} uses a signal error criterion. Here the loss matches the individual frequencies, which can be unstable even when the sum is well approximated. The Gram bounds in \cite{E} and the polynomial ranks of \cite{DB} enter only after the recovery estimate.

\section{An algorithm with one compression}
Form $H_0=(y_{p+q}/M)_{p,q\in I}$ and $H_{lr}=(y_{p+q+r e_l}/M)_{p,q\in I}$ for $1\le r\le L_l$. Let $U$ have orthonormal columns spanning the leading $s$ left singular space of $H_0$. Use the same compression for all shifts,
\[
 B_\tau=U^*H_\tau\overline U,\qquad T_\tau=B_\tau B_0^{-1},
 \qquad \tau=(l,r).
\]
For a trial form $T=\sum_{lr}g_{lr} T_{lr}/\sqrt{d L_l}$ using independent standard circular complex Gaussians ($\E|g|^2=1$). For each simple eigenvalue with right and left eigenvectors $v,w$ compute
\[
                        z_{lr}=w^*T_{lr}v/(w^*v).
\]
For each coordinate take the phase of $z_{l1}$ in cycles, then successively use $r=2,4,\ldots\le L_l$. At each stage choose the lift of $\arg(z_{lr})/(2\pi r)$ modulo $1/r$ nearest the preceding estimate on the circle. Ties are arbitrary. For a defective trial, repeated eigenvalue or undefined phase return any fixed list. Repeat independently and select a list with smallest median distance to the others, including itself. Matching distances are computable by bipartite matching.

\begin{lem}[Common coordinates]\label{lem:diag}
When $3^d\eps\le a\gamma^2/4$, $W=U^*V$ is invertible and
\[
 W^{-1} T_{lr}W=D_{lr}+E_{lr},\qquad
 D_{lr}=\diag(e^{2\pi i r x_{jl}}),\quad \|E_{lr}\|\le C_d\eps/(a\gamma^2).
\]
\end{lem}
\begin{proof}
Every noise Hankel block has maximum absolute row and column sums at most $3^d\eps=:e$. The clean central matrix $V\diag(a_j)V^\top$ has least nonzero singular value at least $a\gamma^2$ by factoring through the coefficient space. Its component orthogonal to $U$ has norm at most $2e$ by the best rank-$s$ approximation property. Thus $\|(I-UU^*)|_{\mathrm{ran}V}\|\le2e/(a\gamma^2)$ and $\sigma_{\min}(W)\ge\sqrt{3}\gamma/2$. With $A=\diag(a_j)$ write
$B_\tau=W( D_\tau A+F_\tau) W^\top$, $D_0=I$, $\|F_\tau\|\le4e/(3\gamma^2)$. Then $E_\tau=(F_\tau-D_\tau F_0)(A+F_0)^{-1}$. This also proves invertibility.
\end{proof}

\begin{lem}[A gap in the mixed pencil]\label{lem:gap}
For $\lambda_j=\sum_{lr}g_{lr}(D_{lr})_{jj}/\sqrt{dL_l}$ and $E=\sum_{lr}g_{lr}E_{lr}/\sqrt{dL_l}$, with probability at least $9/10$ simultaneously
\[
 |\lambda_i-\lambda_j|\ge c_{s,d}D(x_i,x_j)\ (i\ne j),\qquad
 \|E\|\le C_s\max_\tau\|E_\tau\|.
\]
\end{lem}
\begin{proof}
For $v=\|x-y\|_{\R/\Z}$,
\[
 L^{-1}\sum_{r=1}^L|e^{2\pi i r v}-1|^2\asymp\min(1,L^2v^2).
\]
For $Lv\le1$ sum the lower sine bound over $1\le r\le\lfloor L/2\rfloor$, treating $L=1$ directly. For $Lv\ge1$ use the geometric sum bound $1/(2Lv)$ on the mean exponential. The upper bound follows from Lipschitz continuity and boundedness. A complex Gaussian difference thus has variance at least a constant times $D^2/d$. Its small-ball probability at radius $\alpha D$ is at most $C d\alpha^2$. Take a union bound. Also $\E\|E\|_F^2\le s\max_\tau\|E_\tau\|^2$. Markov's inequality completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:joint}]
Write $e_*=\max\{\|E\|,\max\|E_\tau\|\}$. On the good event take the noise constant small enough that $e_*<c_{s,d}\delta/8$. Work in the common coordinates. The two-sided quotient is invariant under similarity. Homotopy from the diagonal matrix, using the diagonal resolvent norm, gives one simple eigenvalue within $e_*$ of each $\lambda_j$. For its right unit vector $v$ the equation in coordinate $i\ne j$ gives
$|v_i|\le 2e_*/|\lambda_i-\lambda_j|$ and the same bound holds for the left unit vector $w$. The off-$j$ norms are at most $2e_*/(c_{s,d}\delta)$ directly from the diagonal equations, so $|w^*v|\ge1/2$. For every shift,
\[
 |z_\tau-(D_\tau)_{jj}|
 \le 2e_*+2\sum_{i\ne j}|w_i v_i|\, |(D_\tau)_{ii}-(D_\tau)_{jj}|
 \le 2e_*+C_{s,d}e_*^2/\delta.
\]
Here each coordinate difference is bounded by $2\pi D(x_i,x_j)$. This cancellation is why a single inverse gap does not multiply the first-order error.

For small enough noise every measured phase has circular error $\le C e_*<1/8$ cycles. If the preceding error was at most $Ce_*/(r/2)$, the correct lift at $r$ is within $3Ce_*/r<1/(2r)$ of that estimate, so induction gives error at most $Ce_*/r$. The last power is greater than $L_l/2$. This proves the one-trial claim. For an odd number $O(\log(1/\beta))$ of trials a strict majority succeed except with probability $\beta$ by Hoeffding's inequality. A good list has median distance at most twice the one-trial bound and the selected list has a good neighbor within that distance. The triangle inequality gives a factor three. The normalized norm statement follows by H\"older.
\end{proof}

\section{Deterministic pairing from dyadic shifts}
There is also a deterministic algorithm using only
\[
 \mathcal T=\{(l,2^a):1\le l\le d,\ 0\le a\le\lfloor\log_2 L_l\rfloor\}
\]
as shifts. The number of scalar pencils tested is linear in $|\mathcal T|$ for fixed sparsity. Directly maximizing a discriminant can require searching many coefficients at once. Instead we increase the number of pair gaps being scored, one at a time.

\begin{thm}[Progressive products of observed gaps]\label{th:dyadic}
Under the noise hypothesis of Theorem~\ref{th:joint}, for a possibly smaller constant, a deterministic algorithm gives the same matching bound using one compression and at most $1+p(2p+1)|\mathcal T|$ eigendecompositions of size $s$, where $p=\binom s2$. The algorithm uses no unknown signal parameters other than $s$. In particular, its selection rule is independent of the smallest separation and the noise level.
\end{thm}
\begin{proof}
For a matrix $A$ define $G_r(A)$ to be the product of the $r$ largest of the $p$ pairwise distances of its eigenvalues, with multiplicities, $G_0=1$. Starting at $A_0=0$, set $A_r$ equal to a maximizer of $G_r$ among
\begin{equation}\label{eq:update}
   \tfrac12(A_{r-1}+tT_\tau),\qquad
   \tau\in\mathcal T,\quad t\in\{0,1/(2p),\ldots,1\}.
\end{equation}
Use the two-sided quotients of $A_p$ with the dyadic matrices and the same phase lifts as before.

For any pair $i,j$ at distance $D_{ij}$ there is a dyadic shift with
\[
              |(D_\tau)_{ii}-(D_\tau)_{jj}|\ge D_{ij}.
\]
Choose a maximizing coordinate, with circular difference $v$. Double until $2^a v\ge1/4$ or until the last available power. In the first case $2^a v\le1/2$ and the chord is at least $\sqrt2$. In the second it is at least $4\cdot2^a v\ge 2L_l v$. Every shift difference is at most $2\pi D_{ij}$.

Each candidate has nonnegative coefficients summing to at most one. In the coordinates of Lemma~\ref{lem:diag} its perturbation has norm at most $e=\max_{\tau\in\mathcal T}\|E_\tau\|$. Its eigenvalues can be matched to the diagonal of the clean combination within $2se$, even for repeated eigenvalues. Indeed the homotopy stays in the union of closed radius-$e$ disks around those entries. Each component has the prescribed count and diameter at most $2se$. Thus for some labeling every measured distance differs from the corresponding clean gap by at most $4se$. When $4se\le\delta$ it is at most $U D_{ij}$ with $U=2\pi+1$.

Sort the true distances as $d_1\ge\cdots\ge d_p$. We show
\[
             G_r(A_r)\ge c_r\prod_{i=1}^r d_i,
 \qquad c_0=1,\qquad c_r=c_{r-1}/(32p)^r .
\]
Label the preceding spectrum by the disk matching. The $r-1$ pairs in its score have measured distances individually at least $c_{r-1}D_{ij}/U^{r-2}$ for $r\ge2$, by bounding the other factors and using the maximal product of $r-1$ true distances. Choose one unused pair of distance at least $d_r$ and its witnessing shift. For each old pair write $a$ for its clean difference and $b$ for its shift difference. At most one grid value has
$|a+tb|<|a|/(8p)$: if any does then $|b|\ge |a|/2$, and two such values would violate the grid spacing. For the added pair at most one value has $|a+tb|<|b|/(8p)$ by the same spacing. There is a common good value.

For clarity take $4se\le \delta\, c_p/(100p U^p)$. Then every old gap $|a|$ is at least three quarters of its measured distance. After division by two in \eqref{eq:update} and the new disk matching, each old measured distance retains at least a $1/(32p)$ fraction and the new measured distance is at least $d_r/(32p)$. These are $r$ distinct pairs, regardless of the labeling used internally by the algorithm. The maximizing score is at least their product. This proves the induction, including the first step with no old pairs.

At $r=p$ each observed distance is therefore at least $c_p D_{ij}/U^{p-1}$, so each clean gap is at least half this bound. The two-sided estimate and phase induction in Theorem~\ref{th:joint} now apply deterministically.
\end{proof}

Only the arithmetic count of the search has polynomial dependence on sparsity in this statement. The displayed sufficient noise constant deteriorates rapidly with $s$. Random mixing gives a less restrictive separation test at the price of a probability of failure.

\begin{cor}[Diameter certificate from one fit]\label{cor:fit}
Let a proposed $s$-term fit have parameters $a_0,\gamma_0,\delta_0$ and normalized mean absolute discrepancy $e_0$ from the data. Every other $s$-term explanation with discrepancy at most $e_1$ lies within $C(e_0+e_1)/(a_0\gamma_0^2)$ of the fit in matching distance, provided $e_0+e_1\le c a_0\gamma_0^2\delta_0$. The competing amplitudes and separation need no lower bounds beyond nonvanishing and distinctness.
\end{cor}
\begin{proof}
Run the deterministic map conceptually on the noiseless samples of the competing explanation. It returns those nodes by the zero-error case. On the same input regard the difference from the proposed fit as noise and apply Theorem~\ref{th:dyadic} again. Use fixed tie rules.
\end{proof}

\section{Optimal exponents for polynomially unisolvent clusters}
Consider one cluster $x_j=x_0+\Delta(u_{j1}/L_1,\ldots,u_{jd}/L_d)$ modulo one, with $u_j$ in a fixed bounded box and $0<\Delta\ll1$. Write $\mathcal V_r(u)=(u_j^\alpha)_{|\alpha|\le r,j\le s}$, using total degree.
\begin{lem}[Interpolation scale]\label{lem:scale}
If $\sigma_{\min}(\mathcal V_r)\ge\kappa>0$ for $1\le r\le s-1$ (as a map from $\C^s$), then $\gamma\ge c\Delta^r$ with $c$ depending only on the box, $s,d,\kappa$. If $\mathcal V_{r-1}$ has a kernel then $\gamma\le C\Delta^r$.
\end{lem}
\begin{proof}
Expand the exponential to degree $r$ after removing the carrier. The resulting matrix is a normalized grid evaluation of monomials $(p/L)^\alpha$ times the diagonal $(2\pi i\Delta)^{|\alpha|}/\alpha!$ times $\mathcal V_r$, with operator error $O(\Delta^{r+1})$. The normalized grid monomial Gram is uniformly positive: any sequence has a subsequence along which each side is constant or tends to infinity. The limiting product measure has at least $r+1$ distinct points on every axis, so a polynomial of degree at most $r$ with zero norm vanishes identically by successive univariate interpolation. This proves the lower bound. A unit kernel vector at degree $r-1$ cancels all lower terms.
\end{proof}

\begin{thm}[Matching minimax hierarchy]\label{th:hier}
Suppose $1\le r\le s-1$ and $\binom{d+r}{r}\ge s$. Fix a sufficiently large box, a sufficiently small $\kappa>0$ and require $\sigma_{\min}(\mathcal V_r)\ge\kappa$. The amplitudes have magnitudes at least $a$. For any normalized $\ell_p$ noise radius $\eps\le c a\Delta^{2r+1}$, $1\le p\le\infty$, the worst-case minimax bottleneck error is
\[
                         \asymp \eps/(a\Delta^{2r}).
\]
The lower bound holds with positive amplitudes in $[a,Ca]$ and even for success probability required strictly above one half. The upper bound is attained by the deterministic procedure of Theorem~\ref{th:dyadic} and with any prescribed high probability by the random procedure of Theorem~\ref{th:joint}.
\end{thm}
\begin{proof}
The singular value assumption gives a uniform lower bound on pair distances in $u$ by testing column differences and bounded polynomial derivatives. Apply Lemma~\ref{lem:scale} and Theorems~\ref{th:joint} and \ref{th:dyadic}. Alternatively, any two compatible signals can use the same random seed on their common observation. With positive probability both errors meet the bound, so the compatible diameter is at most twice it. Returning any feasible signal suffices.

For the lower bound start with the $r+1$ scaled locations $j e_1$ for $0\le j\le r$. They are independent evaluation functionals through degree $r$. Extend them to $s$ independent evaluations in the box by successively choosing a point where some nonzero polynomial annihilated by all previous evaluations does not vanish. This is possible by the dimension assumption and nonempty interior. The resulting positive singular value persists if the first $r+1$ points all move by a sufficiently small common amount in direction $e_1$.

In Rayleigh coordinates on that line take the $2r+2$ ordered locations $z=(j\Delta,j\Delta+\tau)_{j=0}^r$ with $0<\tau\le c_0\Delta$. Give them signed coefficients
\[
 b_i=\frac{C_0 a\,\tau\Delta^{2r}}{\prod_{l\ne i}(z_i-z_l)} .
\]
Their signs alternate, and a fixed $C_0$ makes all magnitudes lie in $[a,Ca]$ since the denominator has one gap $\tau$ and $2r$ gaps comparable to $\Delta$. Separate positive and negative parts into the two signals and include all extension points identically in each. For every sample the difference is $C_0 a\tau\Delta^{2r}$ times the divided difference of $z\mapsto e^{2\pi i n_1 z/L_1}$ of order $2r+1$. Its modulus after removing the prefactor is at most $(6\pi)^{2r+1}/(2r+1)!$ by the simplex integral formula. Set $\tau=c'\eps/(a\Delta^{2r})$ so the midpoint data are admissible for both signals. With constants small relative to all scaled pair distances their matching distance is $\tau$. The two balls of radii below $\tau/2$ are disjoint, proving the lower bounds.
\end{proof}
For $s\le d+1$ a uniformly nondegenerate simplex has $r=1$, so the error is of order $\eps/(a\Delta^2)$ below noise of order $a\Delta^3$. For $s$ points on a line the exponent is $2s-2$. In the plane six points determining quadratics give $r=2$ and exponent four on the stated class. The upper bound applies to every member of the class. The lower bound uses a member containing a collinear subconfiguration.

\section{What can be inferred from fewer rows?}
Theorem~\ref{th:joint} uses explicit shifts, whereas identifiability requires only preservation of differences. Suppose a row map $R$ satisfies
\[
 \|R f\|_2\ge \omega \|f\|_{2,\mathrm{av}}
\]
for every sum of at most $2s$ exponentials on the original array. Here the right norm is root mean square. Any two $s$-term explanations of the compressed data within noise $\xi$ differ on the full array by at most $2\xi/\omega$ in root mean square. In fact one can invoke the algorithm on the \emph{second noiseless signal} with both interpretations. For the second it recovers the list with probability at least $9/10$, since its own noise is zero. For the first apply the stated bound. Hence any feasible $s$-term fit of distinct nodes and nonzero coefficients obeys
\[
 d_B(\widehat X,X)\le C\xi/(\omega a\gamma^2)
 \quad\text{if}\quad \xi\le c\omega a\gamma^2\delta .
\]
Only the true geometry enters. The same argument shows uniqueness at zero noise. By \cite[Theorem 2]{E}, set $n_*=2s$, $N=3^dM$, draw rows with probabilities proportional to
\[
 \prod_l\big[\max\{\min(p_l+1,3L_l-p_l),\,3L_l/n_*^{2d}\}\big]^{-1}.
\]
After scaling each drawn row by $(N B\,\Pr(p))^{-1/2}$ for $B$ draws, that theorem gives an absolute $\omega>0$ simultaneously with probability $1-\beta$ for $B\ge C_d n_*\log^d(2n_*)[n_*\log(2N)+\log(2/\beta)]$. This is a guarantee for feasible fits. The fast pencil calculation above uses the full rectangular data.

\end{document}